\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,geometry,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\newcommand{\Z}{\mathbf Z}\newcommand{\F}{\mathbf F}\newcommand{\Q}{\mathbf Q}
\newcommand{\Gal}{\operatorname{Gal}}\newcommand{\Cl}{\operatorname{Cl}}
\title{Ozaki's realization problem for Iwasawa modules with \(\lambda=0\)}
\author{requirebuzz}\date{First edition}
\begin{document}\maketitle
\begin{abstract}
For every odd prime \(p\), every finitely generated \(\Z_p[[T]]\)-module killed by a power of \(p\) is the ordinary unramified Iwasawa module of a noncyclotomic \(\Z_p\)-extension with one totally ramified prime above \(p\). This answers the \(\lambda=0\) part of Ozaki's Question A at odd primes. We realize the \(p\)-power images of the module simultaneously in a family of horizontal intermediate fields, with norm and ideal-extension maps in both directions.
\end{abstract}
\section{Statements}
Let \(p\) be odd, \(\Gamma=\langle\gamma\rangle\simeq\Z_p\), \(\Lambda=\Z_p[[\Gamma]]\), \(T=\gamma-1\), \(R_e=\Lambda/p^e\), and \(\omega_n=\gamma^{p^n}-1\). Write \(A(E)=\Cl(E)[p^\infty]\). A finitely generated torsion \(\Lambda\)-module has \(\lambda=0\) if and only if it is killed by a power of \(p\), by the structure theorem including the finite kernel and cokernel.
\begin{theorem}\label{main}
Fix \(a,v\ge1\). There is a \(\Z_p\)-extension \(F_\infty/F\) depending only on \(p,a,v\), such that for every \(M\) killed by \(p^a\) and generated by at most \(v\) elements there are infinitely many cyclic \(L/F\) of degree \(p^a\), disjoint from \(F_\infty\), for which the following hold. Put \(K_{b,n}=L^{(b)}F_n\), with \(0\le b\le a\), where \(L^{(b)}/F\) has degree \(p^b\) and \(F_n/F\) has degree \(p^n\). Then
\[
 A(K_{b,n})\simeq M_b/\omega_n M_b,\qquad M_b=p^{a-b}M.
\]
The horizontal action is trivial. Vertical norms are projections and vertical ideal extension from \(n\) to \(m\) is \(\omega_m/\omega_n\). Horizontal norms from \(b\) to \(c\le b\) are multiplication by \(p^{b-c}\) and horizontal ideal extension is induced by \(M_c\subseteq M_b\). The extension \(LF_\infty/L\) is noncyclotomic, with one prime above \(p\), totally ramified, and its ordinary unramified module is \(M\). One may choose the \(L\)'s successively disjoint from the previous finite compositum.
\end{theorem}
Ozaki's \href{https://www.jstage.jst.go.jp/article/jmath1948/56/3/56_3_787/_pdf}{Question A} asks for exact, not pseudo-isomorphic, realization. His Theorems 1 and 2 cover finite modules and modules free over \(R_1\), respectively. We make no claim for positive \(\lambda\) or for \(p=2\).

\section{A stable finite presentation}
There is a presentation
\begin{equation}\label{pres}
 0\longrightarrow V=\bigoplus_{j=1}^r R_{e_j}
 \xrightarrow{Q} Y=\bigoplus_{i=1}^s R_{f_i}\longrightarrow M\longrightarrow0
\end{equation}
with \(r,s\le av\) and \(Y[p^h]\to M[p^h]\) onto for every \(h\).
Indeed each \((p^{i-1}M)[p]/(p^iM)[p]\) embeds into \(p^{i-1}M/p^iM\), a quotient of \(\F_p[[T]]^v\), so it has at most \(v\) generators. Represent them as \(p^{i-1}x\) and allocate \(R_i\) to each \(x\in M[p^i]\). To lift \(z\in M[p^h]\), successively express \(p^{h-1}z\) in the filtration pieces with \(i\ge h\), subtracting the corresponding \(p^{i-h}x\); this reduces to the previous \(h\). For \(I=\ker(Y\to M)\) the lifting gives \(I\cap p^hY=p^hI\). Its \(p\)-graded pieces are free over \(\F_p[[T]]\), of rank at most \(s\). The kernels of \(I/pI\to p^hI/p^{h+1}I\) have free successive quotients and hence admit a common adapted basis. A basis vector first killed at step \(e\) lifts to \(x\) with \(p^ex=p^{e+1}y\); use \(x-py\) to build the summand \(R_e\). The resulting map is an isomorphism on each graded piece. After inverting \(T\), the quotient decomposes over the principal Artin ring \(R_a[1/T]\) and each cyclic generator lifts with its order; hence \(Q\) splits there.

Choose \(h:Y\to V\) with \(hQ=T^c\) by clearing a denominator of the splitting. If \(Q'\) is a map of the same modules and its entries agree modulo \(T^{c+1}\), write \(Q'-Q=T^{c+1}D\); this is a map after division since \(T\) is regular. Then \(Q'=(1+TDh)Q\) with the first factor invertible by completeness. Write \(m=c+1\) and choose \(t\) so \(\omega_t\in T^m R_a\), using \(v_p\binom{p^t}{j}=t-v_p(j)\) for \(0<j\le p^t\). In addition to approximation we must preserve the entry divisibilities \(p^{\max(f_i-e_j,0)}\).

\section{Auxiliary tower and unit bases}
We use the following descent: if a cyclic \(p\)-extension has exactly one ramified prime and that prime is totally ramified, norm identifies the upstairs ordinary class-group coinvariants with the downstairs ordinary class group. In the Hilbert \(p\)-class field of the upper field the inertia maps isomorphically to the cyclic quotient. After killing its normal closure the remaining quotient is the coinvariants of the abelian class-group kernel, and is exactly the lower Hilbert \(p\)-class field by unramified base change. Thus triviality of the lower group implies triviality upstairs by Nakayama. The same applies to any interval in a tower with this property.

Choose an imaginary quadratic \(k\) with \(p\) inert, \(A(k)=0\), and \(k\cap\Q(\mu_{p^\infty})=\Q\). Take \(\Q(i)\) for \(p\equiv3\bmod4\), and \(\Q(\sqrt{-u})\) for \(p\equiv1\bmod4\), with least positive quadratic nonresidue \(u<p\) (squarefree). In the latter case Minkowski bounds the class number by \(\sum_{j\le 4\sqrt p/\pi}\tau(j)\), which is less than \(p\): compare to \(x(1+\log x)\) for \(p\ge17\) and evaluate to \(3,8\) at \(5,13\). Disjointness follows from \(p\) being unramified in \(k\). Write \(k_m\) for the degree \(p^m\) layer of its anticyclotomic \(\Z_p\)-extension, \(x\) for its generator and \(c\) for conjugation. Class field theory gives the tower from the rank-one minus part of principal local units modulo torsion. Its sole prime over \(p\) is totally ramified since \(A(k)=0\); all \(A(k_m)=0\) by descent. Every rational prime \(q\ne p\) inert in \(k\) splits completely vertically because its rational Frobenius is a reflection.

Put \(H=p^{2a}\). Choose by Chebotarev a rational prime \(q_*\) inert in \(k\), \(1\bmod H\), with \(p\) not a \(p\)-th power modulo \(q_*\). This uses \(k(\mu_H,\sqrt[p]{p})\): the real \(p\)-th root is not in an abelian extension, and the two abelian conditions are independent. Let \(J/\Q\) be the real cyclic degree \(H\) field of conductor \(q_*\), with generator \(g\). The prime \(p\) is inert there. Put \(U_m=k_mJ\). Upwards from \(k\) to \(U_0\) only \(q_*\) ramifies, totally at the one prime; upwards from \(U_0\) to \(U_m\) only \(p\) ramifies, totally at the one prime, by unramified base change. Thus \(A(U_m)=0\). The maximal abelian subfield of \(U_m/\Q\) is \(kJ\), unramified at \(p\); hence \(U_m\) is disjoint from \(\Q(\mu_{p^\infty})\).

Put \(P(E)=\mathcal O_E[1/p]^\times\otimes\Z_p\), \(G_m=\Gal(k_m/k)\), \(N_D=\sum_{j<D}g^j\) and \(\mathcal B=\Z_p[g]/(N_H)\). There are \(c\)-fixed, norm-compatible bases
\begin{equation}\label{unit}
 P(U_m)=\Z_p[G_m]u_m\oplus\mathcal B[G_m]w_m.
\end{equation}
The first component is \(P(k_m)\); the second is the kernel of the horizontal norm, with respective valuations \(1,0\) on the basis generators. To prove this, along any cyclic vertical interval use Hilbert 90 and the \(p\)-away divisor sequence: both \(p\)-parts of class groups vanish, and all invariant divisors away from \(p\) extend. Thus \(H^1\) of \(P\) vanishes. The rational representation is a sum of regular characters (the one \(p\)-prime cancels the trivial correction in Dirichlet's formula), so the Herbrand quotient is 1 and norms are surjective. Nakayama and rank give the free rank-one statement for \(P(k_m)\); begin with \(u_0=p\), average lifts by \((1+c)/2\).

For the horizontal norm at \(q_*\), reduction yields a map \(P(k_m)/H\to(\Z/H)[G_m]\) from compatible nonzero residue characters. The augmentation of the image of \(u_m\) is a unit because it is the residue character of \(p\), nonzero modulo \(p\) even after the degree-two residue extension. The map is an isomorphism. A tame totally ramified horizontal norm reduces to an \(H\)-th power, so its image is contained in \(HP(k_m)\), with the reverse inclusion from the norm on base units. The norm divided by \(H\) thus splits integrally. For its kernel \(W_m\), \(W_m/(g-1) W_m=H^1(\langle g\rangle,P(U_m))\simeq(\Z/H)[G_m]\), again by Hilbert 90 and the divisor sequence: the only inertia contribution comes from the free orbit at \(q_*\), with index \(H\). Nakayama and rank show \(W_m\simeq\mathcal B[G_m]\). Norms on \(W_m\) are onto by the compatible splitting. At \(U_0\), conjugation fixes the \(p\)-units: global minus units are roots of unity, with no \(p\)-power roots, and valuation is fixed. Average compatible lifts to obtain \(w_m\).

\section{Rows with controlled divisibilities}
Take \(d=p^N>12av+20\), \(F=U_N\), \(F_n=U_{N+n}\), \(\gamma=x^d\). The inverse limit of \eqref{unit} modulo \(p^a\) is \(P=\bigoplus_i x^i(R_a u\oplus(\mathcal B\otimes R_a)w)\), with \(-\frac{d-1}{2}\le i\le\frac{d-1}{2}\); reducing modulo \(\omega_n\) gives \(P(F_n)/p^a\). The reflection \(c_i=x^{2i}c\) fixes \(x^i u,x^i bw\) and inverts \(\gamma\). Set
\[
 D_f=p^{a-f+1},\quad h_f=H/D_f,\quad
 B_a=\mathcal B,\quad B_e=N_{D_{e+1}}\mathcal B\ (e<a).
\]
These lattices are nested direct summands, by monic division and divisibility. Choose a basis adapted to them containing representatives \(b_a=1\), \(b_e=g^{D_{e+1}}-1\) in \(B_e/B_{e-1}\) for \(1\le e<a\). Their primitivity follows modulo \(p\) from the powers of \(g-1\): the relevant exponent is \(D_{e+1}<D_e-1\). Assign height \(e\) to the basis for \(B_e/B_{e-1}\) and height 0 to \(B_0\). Use the actual basis \(v_{i,*}=x^iu\), \(v_{i,b}=x^i(u+bw)\) with \(*\) of height 0. The submodule \(\mathcal F_e P\) of height \(\le e\) is described by \(u,B_e w\); all basis vectors have valuation one. Valuation is the sum of augmentations.

A tame prime \(\mathfrak q\) above a rational prime \(q\) inert in \(k\) splits completely in \(F_\infty/F\). A residue character \(\chi\) of order \(p^b\) defines a row \(P\to R_b\) by the compatible finite-level rows \(\sum_\sigma\chi(\sigma^{-1}z\bmod\mathfrak q_n)\sigma\); compatibility uses the norm on split residues. The following rational Frobenius types in \(F_t(\mu_{p^a})\) supply the rows:
\[
\begin{array}{c|c|c}
 &(\text{dihedral},J,\text{cyclotomic})&\text{order of }\chi\\ \hline
\text{height zero base row}&(c_i,1,1)&p^a\\
\text{height } f\ge1\text{ base row}&(c_i,g^{D_f},1)&p^a\\
\text{height } f\text{ output row}&(c_l,g^{D_f},1+p)&p^f .
\end{array}
\]
For the latter two, write \(D=D_f,\ h=h_f,\ \delta=1\) or \(1+p\); \(p^a\mid h\) so the Frobenius has order \(2h\). At every level the dihedral component is an involution, so the power \(1+h\) has trivial dihedral component and acts as \(g^D\) on \(J\); its residue character is multiplied by \(\delta\). Restriction to the lower residue field multiplies character values by \(1+q^2+\cdots+q^{2(h-1)}\), of valuation at least \(a\), killing the \(k_{N+n}\) component. For \(\delta=1\) the residue character factors through the norm to \(\F_{q^2}\), and the norm of the \(N_Dw\) component is zero because \(\sum_{j<h}g^{Dj}N_D=N_H\). Thus the row kills \(\mathcal F_{f-1}\). For \(\delta=1+p\) the same holds modulo \(p\). For \(e<f\) the extra factor relating \(N_{D_{e+1}}\) to \(N_D\) evaluates to \(\sum_{j<p^{f-e-1}}(1+p)^j\), of valuation \(f-e-1\). Thus every output row satisfies
\[
 L(\mathcal F_e P)\subseteq p^{\max(f-e,0)}R_f\quad\text{at all levels}. \tag{3}
\]

We record the finite-precision converse, at level \(t\). A height-zero base row permits arbitrary reflection-equivariant specification; a positive-height base row permits it on the quotient by \(\mathcal F_{f-1}\). An output row permits independent specifications of columns \(v_{j,b_e}\) at the divisibility in (3), whenever the chosen indices and all their reflected indices are distinct modulo \(d\). In addition, for finitely many already chosen distinct rational primes split in \(J\) whose selected primes in \(k_N\) are moved by \(c_l\), one can independently prescribe the output character on their \(p\)-adic principal generators.

Here is the Kummer verification. Enlarge the set of \(p\)-units at level \(t\) by the supports of the extra generators and all their rational conjugates. Over \(F_t(\mu_{p^a})\) the Kummer kernel for \(p^b\)-th roots is the full dual of this unit lattice modulo \(p^b\). The Kummer injection holds since the prime-to-\(p\) part of the cyclotomic group is central and acts by a nontrivial scalar on \(\mu_{p^b}\), forcing its \(H^1\) contribution to vanish; units are saturated with respect to taking roots. A lift of a generating scalar of order \(p-1\) has the property that its action minus 1 on the Kummer kernel is invertible. Hence any element of the lower group has a unique lift commuting with it, giving a section. For a chosen Frobenius above, adding a Kummer functional \(\varphi\) to its section lift and taking the \(2h\)-th power yields the functional
\[
 z\longmapsto \varphi\bigl((1+c_i)\Theta_\delta z\bigr),
 \qquad\Theta_\delta=\sum_{j=0}^{h-1}\delta^j g^{-Dj}.
 \tag{4}
\]
This is the orbit sum under conjugation, using \(h\) odd; for height zero simply use \(\Theta=1\). Chebotarev supplies infinitely many primes for every such lift. The \(2h\)-th power computes the residue symbol, while the \(h\)-th power on \(F_t\) gives the reflection fixing the chosen prime. Reflection equivariance of the row follows since the cyclotomic action of \(q^h\) is trivial modulo \(p^a\). Height zero follows by averaging and the invertibility of 2. For positive height, \(\Theta_1\) induces the map \(\Z_p[g]/(N_D)\to\mathcal B\), modulo \(p\) multiplication by \((g-1)^{H-D}\); it is an injection modulo \(p\), hence has primitive image integrally. Thus one can extend any desired linear functional from this image. For output columns with \(e\ge f\), \(\Theta_\delta b_e\) is primitive because its reduction agrees with \(\Theta_1 b_e\) and the exponent of \(b_e\) is \(<D_f-1\) (or \(b_e=1\)). For \(e<f\),
\[
 \Theta_\delta b_e=\big((1+p)^{p^{f-e-1}}-1\big)\Theta_\delta\pmod{p^f},
\]
whose coefficient has exactly valuation \(f-e\). The normalized primitive vectors occur in disjoint summands of \eqref{unit} at distinct chosen and reflected indices, including the distinct finite \(\gamma\)-translates. This proves independent prescription of the row's coefficients. For the extra generators, choose their valuation vectors to be 1 at the selected base prime and 0 elsewhere, using \(A(F)=0\). Their supports under \(g^{-Dj}\) are disjoint by splitting in \(J\); the reflected supports are disjoint already in \(k_N\). Distinct rational primes give independent valuation vectors. Thus (4) allows those specifications independently of the \(p\)-unit values.

\section{Choosing and eliminating rows}
For each column \(j\) of \(Q\) pair \(v_{j,b_{e_j}}\) with \(v_{-j,b_{e_j}}\); leave all other columns single. Let \(C^0:P\to R_a^{Hd-r}\) sum paired coordinates and read the single coordinates. Pair rows are equivariant under \(c_0\), single rows under \(c_i\); heights are preserved. Its kernel has basis \(k_j=v_{j,b_{e_j}}-v_{-j,b_{e_j}}\) and a height-preserving section \(S\) chooses one element of each pair. Put \(l=2r+2\) and \(s_\nu=5r+4+\nu\) for \(1\le\nu\le s\). Our bound on \(d\) makes the chosen \(\pm j\), their \(c_l\)-reflections, and the auxiliary indices distinct where required. For each output row \(i\) of height \(f_i\), use (4) to prescribe, modulo \(\omega_t\), the coordinate \(Q_{ij}\) on the positive choices and zero on the negatives. Denote the compatible output prescription by \(D^0\), with target \(Y\) and weighted sum \(\sigma(z)=\sum_i p^{a-f_i}z_i\).

At the base row \(l,*\) prescribe \(C^0_{l,*}-\sigma D^0\), allowed because the height is zero and it is \(c_l\)-equivariant. Prescribe all other base rows as \(C^0\), allowed by their height. Realize all base rows before choosing the output primes, on distinct rational primes. In particular the \(s_\nu,*\) rows use primes \(\mathfrak s_\nu\) split in \(J\), fixed by reflection \(c_{s_\nu}\) and moved by \(c_l\). This permits the extra generator values below. Realize the output rows \(D\) as prescribed, then add \(\sigma D\) back to the \(l,*\) row to get \(C\). Thus \(C\equiv C^0\bmod\omega_t\), and \(CS\) is an automorphism preserving heights because it is identity modulo \(\omega_t\) and respects the height filtration, as does its inverse by geometric series. A basis for \(\ker C\) is
\[
 k'_j=k_j-S(CS)^{-1}Ck_j\equiv k_j\bmod\omega_t,
 \qquad k'_j\in\mathcal F_{e_j}P.
\]
By (3), \(D_i(k'_j)\) has the required mixed divisibility. Hence the map \(Q'\) given by these columns is \(UQ\) for an automorphism \(U\) of \(Y\) by finite determination; \(D(\ker C)\) is exactly \(Q'V\).

\section{Arithmetic realization and the maps}
At level zero take the sum of the original base characters and output characters weighted by \(p^{a-f_i}\). After the row change this is the augmentation sum on \(C\), which equals valuation: the congruence to \(C^0\) suffices because \(\omega_t\) has augmentation zero. It kills ordinary units. By the ray class exact sequence and \(A(F)=0\), it defines \(L/F\) cyclic of degree \(p^a\), totally ramified at each base prime. At the unique prime above \(p\) it is unramified and inert: on a \(p\)-adic principal generator of that prime the combined character is its normalized valuation 1, forcing a generator as Frobenius by reciprocity (up to sign). Thus \(LF_\infty/L\) has exactly the one totally ramified prime over \(p\). It is noncyclotomic as the original anticyclotomic direction and the cyclotomic direction are independent, also after finite base change.

Let \(Z=R_a^{Hd-r}\oplus Y\). At level \(n\), the genus quotient \(A(K_{a,n})_\Delta\), \(\Delta=\Gal(L/F)\), is the kernel of the sum of the local character coordinates modulo their ordinary unit relations. Indeed it is the largest part of the upper Hilbert \(p\)-class field abelian over \(F_n\). The cyclic quotient makes its commutator generated by the action on the class-group kernel. Over \(F_n\), the largest abelian extension with this relative unramified property has exactly the specified bounded tame inertia and no other ramification; the ray sequence with \(A(F_n)=0\) gives \(Z/\omega_n Z\) modulo the ordinary unit relations. Restriction to \(K_{a,n}\) is the character sum, since the primes split vertically. After the row change it is the sum of base augmentations alone. Ordinary units lift the valuation-zero part of \(P/\omega_nP\) because a \(p\)-unit of valuation one exists. The section \(S(CS)^{-1}\) eliminates all base coordinates with sum zero; the remaining relations are \(D(\ker C)\). Thus
\[
 A(K_{a,n})_\Delta \simeq Y/(\omega_nY+Q'V).
 \tag{5}
\]
On split fibers norm sums coordinates, giving compatibility.

We arrange the extra output specifications so (5) is the ordinary class group itself. At \(n=0\) the eliminated image of a vector \((y,z)\) is \(z-D_0 S y\), using \(C^0\) and the fixed prescribed augmentation \(D_0\). To compute the class of the unique prime over \(\mathfrak s_\nu\) in \(L\), norm its local uniformizer to \(F\) and subtract the principal idele \(\alpha_\nu\) of valuation 1 at \(\mathfrak s_\nu\), 0 elsewhere. Every other designated coordinate then gives minus its character on \(\alpha_\nu\); the prime's own coordinate is fixed by the sum-zero condition. The elimination ignores both the \(s_\nu,*\) and \(l,*\) coordinates, since \(D_0S\) vanishes on the corresponding base \(x^i u\). Thus the result is a fixed vector minus the vector of extra output character values \(\chi_i(\alpha_\nu)\) in \(Y/TY\). Prescribe these values to give the \(\nu\)-th standard generator. There is no circularity: the fixed vector uses existing base primes and the initially prescribed \(D^0\bmod\omega_t\), not the choice of output primes. These classes generate the genus quotient, hence the class group by Nakayama, and each is fixed by \(\Delta\) by total ramification. At every higher level, lifts of these primes norm to these generators (vertical complete splitting); one-prime descent and Nakayama give generation by those lifts, also fixed by \(\Delta\). The case \(s=0\) follows directly from zero coinvariants. Thus (5) gives \(A(K_{a,n})\) itself.

For \(b<a\) put \(h=a-b\). Norm from the top is onto, since any base prime stays totally ramified in the remaining horizontal extension, ensuring trivial intersection with its Hilbert class field. The lower class group also has trivial horizontal action. Its ray coordinates truncate the base rows to \(R_b\), and the output row of height \(f_i\) to \(R_{\max(f_i-h,0)}\), so the output module is \(Y/Y[p^h]\). The same elimination applies after reduction because the splitting of \(C\) descends. The lower genus field after base change is inside the top genus field, and norm agrees with coordinate projection. Consequently the lower class group is
\[
 Y/(\omega_n Y+Q'V+Y[p^h])\simeq M/(M[p^h]+\omega_n M)
 \xrightarrow[\simeq]{p^h} M_b/\omega_n M_b.
\]
Use the lifting property of \eqref{pres} for the first isomorphism, and note that automorphisms of \(Y\) preserve \(Y[p^h]\). This proves the norm formulas. Ideal extension follows by surjectivity of norms and the trace identity for extension after norm: horizontally the trace is a scalar, vertically it is \(\omega_m/\omega_n\). The inverse limit of the top groups is \(M\) by cofinality of the corresponding adic topologies in every \(R_a\). Finally base primes can avoid the ramification of earlier finite composita, and a fresh totally ramified prime makes the new cyclic extension disjoint from the earlier compositum. The degrees are \([F:\Q]=2dp^{2a}\), \([L:\Q]=2dp^{3a}\). This proves Theorem~\ref{main}.

\section{A mixed-exponent example}
For \(a=3\), put \(I_c=(p^c,T)\subset R_3\) for \(c=1,2\), and take \(M=I_1\oplus I_2\). Each \(I_c\) has the exact presentation
\[
 R_{3-c}\xrightarrow{(T,-p^c)^{\mathsf t}}R_{3-c}\oplus R_3
 \xrightarrow{(p^c,T)} I_c.
\]
Indeed the second coordinate in any relation is divisible by \(p^c\) by reducing modulo \(p^c\); division then gives the displayed relation. In both exponent-three output rows the first column must have divisibility by \(p\) and the second by \(p^2\), even at entries intended to be zero. Formula (4), with \(D_3=p\), supplies the factors \(p\) and \((1+p)^p-1\), with distinct valuations \(1,2\).

Put \(q=p^n\). For \(1\le b\le3\), the summand \(p^{3-b}I_c/\omega_n p^{3-b}I_c\) is abstractly
\[
 \begin{cases}
  (\Z/p^b)^{q},& b\le c,\\
  (\Z/p^b)^{q-1}\oplus\Z/p^{b-c}\oplus\Z/p^c,& b>c.
 \end{cases}
\]
For \(b\le c\) use \(TR_b\simeq R_b\). For \(b>c\) the displayed presentation with 3 replaced by \(b\) reduces to the integral cyclic difference matrix, whose Smith form has \(q-1\) ones and one zero. Performing the same source column basis change in the second component proves the formula. Thus the top class group in the example is
\((\Z/p^3)^{2(q-1)}\oplus(\Z/p^2)^2\oplus(\Z/p)^2\).
At \(b=1,n=0\), both order-\(p\) classes capitulate horizontally at \(b=3,n=0\), since \(p^2T\in T I_c\). This illustrates why the horizontal inclusion on \(M_b\) need not induce an injection at a fixed vertical layer. These formulas are module and integer calculations, not a numerical search for explicit auxiliary primes.

\section*{Scope}
This construction concerns ordinary class groups and exact module realization, rather than pseudo-isomorphism or cyclotomic realizations. The localization question in a separate companion project is not used here. The proofs use standard class field theory, Hilbert 90, Kummer theory and Chebotarev, and elementary complete local algebra.

\medskip\noindent AI tools used: ChatGPT
\end{document}